\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.83in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdfstartview=FitH}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title[Nagura's Lemma and Ramanujan's Proof of Bertrand's Postulate]{An Error in Nagura's Lemma and the Sharp Constant\\ in Ramanujan's Proof of Bertrand's Postulate}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{29 December 2026\qquad DOI\enspace\href{https://doi.org/10.5281/zenodo.25766341}{10.5281/zenodo.25766341}}
\newcommand{\leanarchive}{The Lean sources and verification logs accompany this paper in a separate ZIP archive.}
\begin{document}

\begin{abstract}
\setlength{\abovedisplayskip}{4pt}\setlength{\belowdisplayskip}{4pt}
In his proof of Bertrand's postulate, Ramanujan bounded a logarithmic factorial quotient by $3x/4$. We find the optimal coefficient $(\log 218790)/17=0.7232863320\ldots$, attained only at $x=17$. Nagura's 1952 generalization of the underlying gamma comparison has a false lower bound for every integer $n\ge2$. We determine the exact supremum of the error on each unit interval. Failures occur arbitrarily close to each of $2,3,\ldots,n$ from the left, and $n$ is the least starting point for validity thereafter. Nagura uses the comparison only in its valid range, so his prime-interval theorem and Ramanujan's proof both stand. Lean~4 verifies the sharp constant, the equality case and the corrected bounds.
\end{abstract}
\maketitle
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}
\vspace{-1.8em}
\section{The optimal coefficient}
For real $x>0$ put
\[
 S_n=\frac{n!}{\lfloor n/2\rfloor!^2},\qquad
 R(x)=\log S_{\lfloor x\rfloor}=\log\lfloor x\rfloor!-2\log\lfloor x/2\rfloor!.
\]
In his 1919 proof of Bertrand's postulate \cite[p.~181, (8)]{R}, reprinted in \cite[p.~208]{C}, Ramanujan obtains $R(x)<3x/4$. The parity matters since $S_{2m}=\binom{2m}{m}$, whereas $S_{2m+1}=(2m+1)S_{2m}$.
\begin{theorem}\label{best}
For every real $x>0$, $R(x)\le Cx$ with $C=(\log 218790)/17$.
Equality holds exactly at $x=17$. Thus $C$ is the least constant in the weak inequality and the infimum of the constants in the strict inequality.
\end{theorem}
\begin{proof}
Since $S_0=1$ and $R$ is constant on $[n,n+1)$, it suffices to treat positive integers.
For $m=\lfloor n/2\rfloor$ we have
\[
 \frac{S_{n+2}}{S_n}=\frac{(n+1)(n+2)}{(m+1)^2}
 \le 4+\frac{2}{m+1}.
\]
For all $n\ge16$ this is at most $38/9$. The strict comparison
$38^{17}<9^{17}\cdot218790^2$ gives
$\log S_{n+2}-\log S_n<2C$.
For $1\le n<17$ the table gives $S_n^{17}<218790^n$ by direct calculation.
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}r|rrrrrrrrr@{}}
\toprule
$n$ &1&2&3&4&5&6&7&8&9\\
$S_n$&1&2&6&6&30&20&140&70&630\\
\midrule
$n$&10&11&12&13&14&15&16&17&\\
$S_n$&252&2772&924&12012&3432&51480&12870&218790&\\
\bottomrule
\end{tabular}
\end{center}
Induction in steps of two now proves the assertion for integers, with equality only at $17$. For $n<x<n+1$ we have $\log S_n\le Cn<Cx$.
\end{proof}

To check $C<3/4$, use $218790<(17/16)^{204}$ and $\log(17/16)\le1/16$.

\subhead{Related work}
Luschny \cite[\S5.3]{L} relates the swinging factorial $S_n$ \cite{O} to Bertrand's postulate. Meher and Murty \cite[Lemmas 1--2]{M} give elementary estimates, including $S_{\lfloor x\rfloor}\le6^{x/2}$ for $x\ge1$. Silberger \cite[p.~130]{S} also avoids the gamma function and Stirling's formula. We make no claim to priority.

\newpage
\section{The sharp range of Nagura's lemma}
Write $L=\log\Gamma$ and $T(x)=\log(\lfloor x\rfloor !)$. For an integer $n\ge2$ put
\[
 A_n(x)=\frac{L(x)}n-L\left(1+\frac{x-1}n\right),\quad
 B_n(x)=\frac{T(x)}n-T(x/n),\quad
 U_n(x)=\frac{L(x+1)}n-L\left(\frac{x+1}n\right).
\]
Nagura \cite[Lemma~1, p.~177]{N} states $A_n(x)\le B_n(x)$ for $x\ge1$ and $B_n(x)\le U_n(x)$ for $x\ge n$. The next theorem gives the sharp starting point for the first assertion.

\begin{theorem}\label{general}
For integers $n\ge2$ and $k\ge1$ the exact upper bound on the error is
\begin{equation}\label{error}
 \sup_{k\le x<k+1}\bigl(A_n(x)-B_n(x)\bigr)
 =\log\bigl(\lfloor k/n\rfloor !\bigr)-L(1+k/n).
\end{equation}
The lower bound fails throughout $(1,2)$ and, for every $1\le k<n$, arbitrarily close to $k+1$ from the left. Both bounds hold for all $x\ge n$, and no smaller starting point suffices.
\end{theorem}
\begin{proof}
Both $A_n$ and $U_n$ are nondecreasing on $[1,\infty)$. To see this directly, take $1\le x<y$ and put $a=1+(x-1)/n$, $b=1+(y-1)/n$. Both $x$ and $b$ lie in $[a,y]$. Replace $L$ at these two points by its upper chord on that interval. Since $x+nb=na+y$, this gives
\[
 L(x)+nL(b)\le nL(a)+L(y).
\]
For $U_n$ the same argument uses $x+1,y+1$ and $a=(x+1)/n$, $b=(y+1)/n$.

On $[k,k+1)$ put $m=\lfloor k/n\rfloor$. Then $\lfloor x/n\rfloor=m$, since $mn\le k<k+1\le(m+1)n$. Thus $B_n$ is constant there. Continuity and monotonicity give
\[
 \sup_{k\le x<k+1} A_n(x)=A_n(k+1)=\frac{\log(k!)}n-L(1+k/n).
\]
Subtracting $B_n(k)$ proves \eqref{error}. In particular the endpoint is approached from the left, before the factorial changes.

If $k<n$, then $m=0$ and $1<1+k/n<2$. Strict log-convexity and $\Gamma(1)=\Gamma(2)=1$ give $L(1+k/n)<0$. Thus the supremum is positive, and the left limit gives the claimed failures. Taking $k=n-1$ proves sharpness of the starting point. In the first interval strict convexity also gives
\[
 L\left((1-1/n)\cdot1+x/n\right)<L(x)/n\qquad(1<x<2),
\]
so $A_n(x)>0=B_n(x)$ throughout.

If $k\ge n$, then $m\ge1$ and $1+k/n\ge m+1\ge2$. Monotonicity of $\Gamma$ on $[2,\infty)$ gives $L(1+k/n)\ge L(m+1)=\log(m!)$, proving the lower bound. For the upper bound, $(k+1)/n\in[m,m+1]$. By convexity,
\[
 L((k+1)/n)\le\max\{L(m),L(m+1)\}=\log(m!).
\]
Consequently $B_n(x)=B_n(k)\le U_n(k)\le U_n(x)$.
\end{proof}

\subhead{Where the comparison breaks}
Nagura's second inequality in the chain at the foot of p.~177 needs $\Gamma(1+k/n)\ge m!$. For $1\le k<n$ this inequality is strictly reversed. The constant in \eqref{error} is exactly the resulting discrepancy in logarithms.

\newpage
\section{Consequences for the two prime-interval proofs}
\subhead{Ramanujan's comparison}
At $n=2$, $2B_2(x)=R(x)$. Doubling the two bounds gives Ramanujan's (7) \cite[p.~181]{R}, printed without an explicit range.\footnote{The shift $1/2$ is discussed in \href{https://math.stackexchange.com/questions/338999}{Math.\ Stack Exchange question 338999} (2013).}
\begin{equation*}\tag{R7}\label{eq7}
 A(x)\le R(x)\le A(x)+\log x,\qquad
 A(x)=L(x)-2L\left(\frac{x+1}{2}\right).
\end{equation*}
\begin{proposition}\label{range}
For $x>0$, \eqref{eq7} holds if and only if $x=1$ or $x\ge2$.
\end{proposition}
\begin{proof}
Theorem~\ref{general} gives both bounds from $2$ onwards, and the lower bound fails on $(1,2)$. At $1$ all three expressions vanish. For $0<x<1$ the two outer bounds occur in reverse order.
\end{proof}

Ramanujan uses the lower bound in his (9) only for $x>300$. His (8) follows from Theorem~\ref{best}, and $R(x)=0$ for $0<x<2$. Thus the missing range does not affect his proof of Bertrand's postulate.

\subhead{Nagura's prime interval}
Nagura's theorem gives a prime between $x$ and $6x/5$ for every $x\ge25$. The two applications of his lemma on p.~178 of \cite{N} can be checked separately. In the estimate leading to (1) he uses
\[
 B_2(x)+B_3(x)+B_7(x)+B_{43}(x)+B_{1806}(x)
 \qquad (x\ge1806).
\]
Each term is bounded above. In the estimate leading to (2) he uses
\[
 B_2(x)+B_3(x)+B_5(x)-B_{30}(x)
 \qquad (x\ge30).
\]
Here he needs lower bounds for the first three terms and an upper bound for the last. In both sums the coefficient of $T(x)$ is $1$, since
\[
 \frac12+\frac13+\frac17+\frac1{43}+\frac1{1806}=1,\qquad
 \frac12+\frac13+\frac15-\frac1{30}=1.
\] In each application $x$ is at least every index used, so the correction leaves the proof of the prime-interval theorem intact.

\subhead{Formal verification}
Lean 4.28.0 and Mathlib check Theorem~\ref{best}, including uniqueness and $C<3/4$, Theorem~\ref{general}, the failure throughout $(1,2)$ and Proposition~\ref{range}. The formalization multiplies Nagura's three expressions by $n$ and proves \eqref{error} by characterizing all upper bounds. The historical applications above are checked against the printed proofs. \leanarchive\par
\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. OpenAI's ChatGPT assisted with the mathematical arguments, literature search, computations, Lean formalization and drafting. The author directed the research, determined its scope and is responsible for the final review and approval of the manuscript.\par}
\begingroup
\setlength{\parskip}{0pt}

\endgroup
\end{document}